\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={What pair interactions must attention keep?},
pdfsubject={Static bit complexity of categorical softmax attention}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}

\newcommand{\T}{\mathsf T}

\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries What pair interactions must attention keep?\par}
\vspace{.44em}
{\large Static memory for bounded and unrestricted softmax queries\par}
\vspace{.55em}
{\normalsize Kunal Tyagi\par}
{\small\href{mailto:hello.jay.tyagi@gmail.com}{\textnormal{hello.jay.tyagi@gmail.com}}\par}
\vspace{.22em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
An attention head stores an ordered pair of categories and a sign at each position. How many bits suffice to answer every future query about a fixed history? For $n\ge2$ positions, $d\ge8$ categories and uniform additive error $0<\eps\le1/20$, we determine the worst-case static memory up to constant factors. The answer is the entropy of allocating $k$ units to $d^2$ cells. With queries in the unit $\ell_1$ ball, $k=\min(n,1/\eps)$. For unrestricted queries, $k=(d^2/\eps)\ln(1+n\eps/d^2)$. Both lower bounds hold for nonnegative queries supported on at most two coordinates. For $R\ge1$ on the $\ell_1$ ball of radius $R$, the effective budget becomes $\min(n,e^{3R}/\eps)$ whenever it is at most $d$. Both endpoint laws extend to fixed higher orders. A separate construction exhibits substantial residual entropy even when both marginal tables are free. For implementation we combine exact marginals with certified intervals for the joint counts. On one fixed projection of handwritten digits the intervals often make retaining individual pair counts unnecessary. In a pretrained encoder, the error from replacing keys by two categories exceeds the gain from storing their interactions.
\end{abstract}

\section{One coordinate can conceal a joint effect}

Suppose each stored key names its two strongest features in order. A query on a single feature can measure how often that feature appeared in first and second place, separately for each value. Two features queried together can expose an association invisible to all those measurements. For instance, give the four cells of a $2\times2$ table alternating signs. Reversing every sign leaves both marginal tables unchanged. It reverses a joint response.

The issue is quantitative. A single association may carry very little weight in a long history. At bounded query strength many associations can be discarded at once. At high strength a query can select a row and compare the count in a particular cell against a known reference. Exposure of this reference through a \emph{normalized scalar} is central to the memory lower bound.

Relative count codes also appear in He and Yu \cite{hy1,hy2}. There a common continuation can supply a mass reference. In our lower bound the reference is inside the frozen history, and a two-coordinate query compares a cell with it. The observation models have different resources.

\smallhead{A consequence.}
Fix an accuracy below $0.05$ and take $n=d$. For the bounded head defined below, the memory is of order $\log d$ bits. Allowing the query norm to grow to order $\log d$ raises the requirement to order $d\log d$ bits, even with the same two active query coordinates allowed. This is a change in how much of the history is observable. The history does not grow during a read.

\smallhead{Why study two positions?}
This is the smallest categorical case with a genuine joint term. Expanding the exponential in powers of the logit gives many terms, even for a two-coordinate key. Expanding instead across its occupied coordinates gives an exact identity with a single joint term. Its error can be tested using bounds from contingency tables.

\smallhead{Scope.}
The model isolates a categorical score. We make no assumptions on how the categories were learned. We do not address training, arbitrary dense keys, or the cost of adapting a state after a new token arrives.

\section{Two memory laws}

There are $n$ tokens $(i,j,\sigma)$ with $i\ne j$ in $[d]$ and $\sigma\in\{+1,-1\}$. Their counts are $X^\sigma_{ij}$. For $u\in\R^d$ define
\[
 Z_\sigma(u)=\sum_{i\ne j} X^\sigma_{ij} e^{3u_i+u_j},
 \qquad f_X(u)=\frac{Z_+(u)-Z_-(u)}{Z_+(u)+Z_-(u)}.
\]
This is dot-product softmax with key $(3e_i+e_j)/4$, query $4u$ and scalar value $\sigma$. A static encoder maps each history to at most $2^b$ states. With $d,n,\eps$ and query domain $U$ public, a decoder must approximate $f_X$ within $\eps$ simultaneously for all $u\in U$. Denote the least integer $b$ by $b(U)$. We charge only the final state and allow arbitrary computation and real arithmetic on the query.

Write $D=d^2$, $M=2d(d-1)$ and
\[
 H(x,y)=x\log_2(1+y/x)+y\log_2(1+x/y).
\]

\begin{theorem}\label{th:entropy}
For $d\ge8$, $n\ge2$ and $0<\eps\le1/20$, with universal implied constants,
\begin{align}
 b(\{u:\nm{u}_1\le1\})&=\Theta\bigl(H(D,\min(n,1/\eps))\bigr),\label{eq:bounded}\\
 b(\R^d)&=\Theta\!\left(H\!\left(D,\frac{D}{\eps}\ln(1+n\eps/D)\right)\right).\label{eq:large}
\end{align}
The first order holds even for nonnegative queries with at most two nonzero entries in the ball. In the second, such queries with each entry at most $\ln(100n/\eps)$ already suffice for the lower bound.
\end{theorem}

The first rate stops growing with $n$ once $n\ge1/\eps$. At fixed $d,\eps$, the second grows as $\Theta(d^2\log\log n)$ as $n$ tends to infinity. Even an extremely strong query need not expose exact counts at fixed accuracy. At $n=1$ the response is just the stored value.

\smallhead{Metric entropy.}
Equivalently $b(U)$ is the ceiling of the base-two logarithm of the
external covering number of $\{f_X:X\text{ has length }n\}$ in
the supremum distance on $U$, at radius $\eps$ with closed balls.
Each decoded function is one center. Conversely a nearest admissible center gives a code. Centers need not themselves be attention responses.

\smallhead{Counting convention.}
For integers $x,y\ge1$,
\[
 \tfrac12 H(x,y)\le\log_2 \binom{x+y}{x}\le H(x,y).
\]
For the lower bound take the larger of $x\log_2(1+y/x)$ and its transpose, using the product formula. For the upper bound retain one term of the binomial expansion of $(x/(x+y)+y/(x+y))^{x+y}$. Monotonicity and homogeneity of $H$ absorb fixed rescalings. Thus the number of bits to index all weak compositions of $k$ units among $M$ cells is $\lceil\log_2\binom{M+k-1}{k}\rceil=\Theta(H(D,k))$.

\smallhead{Separation criterion.}
Histories at sup distance greater than $2\eps$ need different states. The same packings give the lower bounds up to additive constants for randomized encoders with simultaneous success probability at least $2/3$ per history. Fix all coins to maximize the number of successful histories in the packing. At least two thirds survive. This argument requires simultaneous success, a stronger condition than success separately on each query.

\section{Bounded queries and controlled rounding}

Write $N_\sigma$, $R^\sigma$, $C^\sigma$ for the total, row sums and column sums of $X^\sigma$. Define $A_i=e^{3u_i}-1$, $B_j=e^{u_j}-1$. The exact expansion
\begin{equation}\label{eq:parts}
 Z_\sigma=N_\sigma+A^\T R^\sigma+B^\T C^\sigma+A^\T X^\sigma B
\end{equation}
isolates one interaction term. In particular, a one-coordinate probe sees zero interaction since $X^\sigma_{ii}=0$.

\smallhead{Upper bound.}
Take $h=\min(n,\lceil129/\eps\rceil)$. Round the table $h X/n$ to a nonnegative integer table of mass $h$ so that every cell, row, column and class total lies between the floor and ceiling of its fractional value. To see feasibility, send $h$ units from a source through two class vertices, then through the respective rows and columns to the sink. Cell arcs stay within each class. Close the circulation by a fixed return arc. On each arc use the floor and ceiling of its displayed fractional flow as capacities. Every vertex meeting a nonintegral arc meets at least two by conservation. On an undirected cycle of such arcs, increase the forward flows and decrease the reverse flows until one reaches a boundary. This preserves feasibility and reduces the number of nonintegral arcs. It terminates at an integral circulation, a standard rounding argument related to \cite{round}.

Let $\widehat Z_\sigma$ denote the new mass divided by $h$ and $z_\sigma=Z_\sigma/n$. Let $p,q$ be the sums of the positive and negative parts of $u$,
and $m$ the largest absolute negative entry or zero if none.
Positive entries contribute at most $e^{ap}-1$ to
$\sum_i|e^{au_i}-1|$ by superadditivity. For the negative entries
retain the largest term exactly and bound the rest by $a(q-m)$.
In particular, with $D_a=e^{a(1-q)}+1-e^{-am}+a(q-m)$,
\[
 |\widehat Z_\sigma-z_\sigma|\le (1+\nm A_1)(1+\nm B_1)/h
 \le D_3D_1/h,\qquad z_++z_-\ge e^{-2m-q}.
\]
The last inequality uses $i\ne j$.
For any nonnegative masses $z,z'$ with positive sums and respective responses $f,f'$, writing $\Delta=z'-z$ yields
\begin{equation}\label{eq:ratio}
 f'-f=\frac{(1-f')\Delta_+-(1+f')\Delta_-}{z_++z_-}.
\end{equation}
The resulting error bound is $2e^{2m+q}D_3D_1/h<129/h$,
and the error is zero if $h=n$. For a reproducible numerical
inequality partition $0\le m\le q\le1$ into squares of side $1/1024$.
In each positive factor replace $m,q$ by the endpoints maximizing
each summand separately. For the negative exponential use
$-1/E(am_{\rm high})$ with the rational upper polynomial and tail
$E$ of Section~\ref{sec:envelope}. The maximum upper bound is
below $128.402$ by the integer check in the supplement.
Combining the negative coordinates as $1-e^{-aq}$ would be
invalid since that expression is subadditive. Encode the rounded composition. The coarsening retains only input cells and allows integer multiplicities.

\smallhead{Lower bound at fine accuracy.}
Take disjoint sets of $m=\lfloor(d-2)/2\rfloor$ row and column coordinates. On this $m\times m$ rectangle place $n'=\lfloor n/2\rfloor$ positive tokens. Put $a=n-n'$ negatives on the two unused anchor coordinates. Use pair probes $u=(e_i+e_j)/2$ and their two singleton halves. The negative mass stays $a$ and $Z_+\le a e^2$. If histories share a state then $|\Delta f|\le2\eps$ and
\[
 |\Delta Z_+|\le a(1+e^2)^2\eps
\]
by $Z_+=a(1+f)/(1-f)$ or direct subtraction. Subtracting the two singleton measurements from the pair measurement and adding $n'$ gives $\gamma X^+_{ij}$, where $\gamma=(e^{3/2}-1)(e^{1/2}-1)$. Thus $|\Delta X^+_{ij}|\le 3(1+e^2)^2 n\eps/\gamma<100n\eps$.

For $\eps\le1/512$ take $h_0=\lfloor100n\eps\rfloor+1\le n'$. Place $h_0$ copies of each unit of a weak composition of $\lfloor n'/h_0\rfloor$ into $m^2$ cells, adding the same leftover tokens to a fixed positive cell. Any two compositions differ by at least $h_0$ in some cell after scaling. Counting gives the lower bound in \eqref{eq:bounded} since $m^2=\Theta(D)$ and $\lfloor n'/h_0\rfloor=\Theta(\min(n,1/\eps))$.

\smallhead{Coarser accuracy.}
For $1/512<\eps\le1/20$ put all positives on a single cell. A pair probe at that cell gives logit $2$ there and at most $3/2$ on every other candidate. With $r=n'/a\in[1/2,1]$, the response separation is at least
\[
 \frac{2r(e^2-e^{3/2})}{(1+r e^2)(1+r e^{3/2})}>0.12>2\eps.
\]
The fraction decreases on this interval by differentiation. The $m^2$ choices imply $\Omega(\log D)$ bits, which suffices as $1/\eps$ is bounded. This proves \eqref{eq:bounded}.

\subsection{An intermediate range with matching bounds}

Let $U_R=\{u:\nm u_1\le R\}$ and $k_R=\min(n,e^{3R}/\eps)$.
For $R\ge1$ the bounded construction costs $O(H(D,k_R))$.
If $k_R\le d$, this order is necessary even on nonnegative
two-coordinate queries. The restriction on $k_R$ leaves a gap
when many cells must share each row.

\smallhead{Upper bound.}
Let $p,q$ be the positive and negative masses of $u$,
$m$ the largest negative magnitude (zero if absent), and $t=q-m$.
The total mass divided by $n$ is at least $e^{-2m-q}$ because
the key indices differ. In the rounding error keep the exact
coefficient sum
\[
   1+\nm A_1+\nm B_1+\sum_{i\ne j}|A_iB_j|.
\]
On the negative indices the two norms are at most $1+3t$ and $1+t$.
On positive indices they are at most $e^{3p}-1$ and $e^p-1$.
For the positive-positive cross term, summing first over the
second index gives the bound
$\sum_{u_i>0}(e^{3u_i}-1)(e^{p-u_i}-1)$.
The possible term $u_i>p/2$ is at most $e^{3p}$. The others sum to
at most $3p e^{2p}$, by $e^{3x}-1\le3x e^{3x}$.
Thus the entire coefficient sum divided by the mass is at most
$C(1+t)^2e^{3p+2m+q}\le C'e^{3R}$ since $2m+q=3q-2t$.
Apply \eqref{eq:ratio} and round to $\min(n,\lceil C''e^{3R}/\eps\rceil)$ units.

\smallhead{Matching row code.}
Put $k=\lfloor k_R/1024\rfloor$. For $k<8$ the bounded lower bound
already suffices because $k_R$ is then absolutely bounded.
Otherwise use $k$ fixed rows, each assigned a different column
from $\lfloor(d-2)/2\rfloor$ data columns disjoint from the rows.
Give each chosen cell $b=\lfloor n/(2k)\rfloor$ positive copies.
The remaining $a=n-kb$ negatives use two spare coordinates.
For a row whose assignment differs, query it at
$\log(F)/3$ and its column in the first assignment at $1/2$, with
\[
 F=1+16\eps n/b,\qquad G=e^{1/2}.
\]
Indeed $F\le1+64\eps k\le1+e^{3R}/16\le e^{3R-3/2}$.
Write $x=16\eps$ and $y=b(G-1)/n\le .041$.
The two total masses divided by $n$ are $1+Gx+y$ and at most
$1+x+y$. Their normalized answers differ by at least
\[
 \frac{2(a/n)x(G-1)}{(1+x+y)(1+Gx+y)}>2\eps
\]
since $x\le .8$ and $a/n\ge1/2$. There are at least
$(d/4)^k$ assignments, yielding the claimed order since
$k_R\le d$. The argument uses the first coordinate to amplify
an entire row and the second to distinguish its assigned column.

\smallhead{Euclidean ball.}
On $\nm u_2\le1$, write $k_2=\min(n,\eps^{-2})$. The cost is
$O(H(D,k_2))$, sharp when $d\ge k_2^2$.
Indeed sampling $h$ tokens independently from the history gives
total expected squared error $O(1/h)$ in all normalized
class totals, margins and tables together, using Euclidean and
Frobenius norms. Each sampled token has exactly four unit
indicators. Fix one realization meeting this bound. Since
$\nm A_2\le e^3-1$ and $\nm B_2\le e-1$, Cauchy--Schwarz in
\eqref{eq:parts} and \eqref{eq:ratio} give uniform $O(h^{-1/2})$
error. Encode the cheaper of that composition and the exact one.

For the converse take $l=\lfloor c k_2\rfloor$ with $c$ small.
If $l<2$ use the bounded lower bound. Otherwise choose $l$ rows
from $d-3$ available coordinates, using a fixed extra column and
two spare negative anchors. Each selected row has
$\lfloor n/(2l)\rfloor$ positive copies, and all remaining tokens
are negative. Greedy packing gives $\exp(\Omega(l\log(d/l)))$
sets with more than $l/2$ exclusive rows in either direction.
Indeed one choice deletes at most
$2^l(2ed/l)^{l/2}$ of at least $((d-3)/l)^l$ sets.
Query the exclusive rows at $1/\sqrt l$. The positive masses
differ by at least $3n/(8\sqrt l)$ since $e^z-1\ge z$,
and both total masses are at most $ne^3$. The common negative
mass is at least $n/2$, giving separation at least
$3e^{-6}/(8\sqrt l)>2\eps$ for small $c$.
The claim concerns static codes for the full Euclidean ball.
\section{Unrestricted queries and relative counts}

\smallhead{Upper bound.}
For $\delta=\eps/8$ construct the integer levels
\[
 a_0=0,\qquad a_{r+1}=\max\{a_r+1,\lceil(1+\delta)a_r\rceil\}.
\]
Replace each count $x$ by the largest $a_r\le x$. Zero stays zero. A positive count is either exact or $x<(1+\delta)a_r$. The deficit is at most $\delta x$. Positive exponential weighting preserves this relative bound in each channel, regardless of the size of the query. Equation~\eqref{eq:ratio} now gives absolute error at most $2\delta$.

An independent fixed-width code for each level index would charge even empty cells. Instead, $a_{r+1}-a_r\ge\max(1,\delta a_r)$ implies
\[
 1+\delta a_{r+1}\ge (1+\delta/2)(1+\delta a_r).
\]
Summing the corresponding bound on the indices $r_\ell$ of the $M$ cells and applying Jensen's inequality gives
\[
 \sum_{\ell=1}^M r_\ell
 \le\frac{\sum_\ell\ln(1+\delta x_\ell)}{\ln(1+\delta/2)}
 \le\frac{M\ln(1+\delta n/M)}{\ln(1+\delta/2)}
 =O\!\left(\frac D\eps\ln(1+n\eps/D)\right).
\]
A slack cell converts this public integer budget, rounded up, to a weak composition of fixed sum. This proves the second upper bound including the sparse regime $n\ll D$.

\smallhead{Why the lower bound needs a reference.}
A query isolating one pure positive cell would reveal only its sign. We arrange for the first query coordinate to select an entire row and the second to multiply a single cell relative to a known background in that row. The magnitude of the second coordinate can depend on the two candidate histories being separated.

\subsection{Reading a count with two nonnegative coordinates}

Use the same disjoint sets of $m$ row and $m$ column indices as in Section~3, and two spare indices $s,z$. Each used row $i$ has exactly $L$ positives and $L$ negatives. Negatives always use column $z$, while positives may use a data column or $z$. Pad the total length with tokens at $(s,z)$. Set $T=\ln(100n/\eps)$. To read cell $(i,j)$ with count $x=X^+_{ij}$, choose
\[
 u_i=T,\qquad u_j=\ln(1+2L/a),\qquad u_\ell=0\ \ (\ell\ne i,j),\qquad a\ge1.
\]
The second entry is at most $T$. Within the selected row the positive mass is $e^{3T}(L+2Lx/a)$ and the negative mass is $e^{3T}L$. Thus the row response is exactly $x/(x+a)$. Outside this row the total mass is at most $n e^T$, since the data rows and columns are disjoint. The full response differs by at most $2n e^{-2T}\le\eps/50$.

\smallhead{Sparse histories, $n<D$.}
Take $r=\min(m,\lfloor n/2\rfloor)$ used rows, and
\[
 L=\min\{\lfloor m/2\rfloor,\lfloor n/(2r)\rfloor\}.
\]
In each row choose any $L$ distinct data columns for its positives. Querying with $a=1$ separates absence from presence with row responses $0$ and $1/2$, so all $\binom mL^r$ histories need distinct states. To verify the order, if $n<2m$ we have $L=1$ and $r=\Theta(n)$, giving $\Omega(n\log d)$ bits. Otherwise $r=m$, $L=\Theta(n/m)$ since $m\ge d/4$ and $n<D$, and $m/L\ge2$. The product bound gives
\[
 r\log_2\binom mL\ \ge\ rL\log_2(m/L)
   =\Omega\bigl(n\log_2(1+D/n)\bigr).
\]
This is $\Omega(H(D,n))$. For $n<D$ the second argument in \eqref{eq:large} is of order $n$.

\smallhead{Dense histories, $n\ge D$.}
Put $R=\lfloor n/(2m^2)\rfloor$ and $L=mR$. In each cell independently choose $x$ from the levels $h_0=0$, $h_{\ell+1}=\max(1,\lceil(1+16\eps)h_\ell\rceil)$ up to $R$. Complete each row to $L$ positives using column $z$. For two differing counts choose $a$ equal to the smaller positive count, or $1$ if either is zero. The row response gap is at least $1/2$ in the zero case and otherwise at least $16\eps/(4+32\eps)$. Both exceed $2\eps+2\eps/50$.

By induction $h_\ell\le((1+16\eps)^\ell-1)/(16\eps)$, so the number of available levels is at least $1+\lfloor\ln(1+16\eps R)/\ln(1+16\eps)\rfloor$. As $R=\Theta(n/D)$ and $R\ge1$, the resulting bit lower bound is
\[
 \Omega\left(D\log_2\left(1+\frac1\eps\ln(1+\eps n/D)\right)\right).
\]
This matches \eqref{eq:large} because its second argument is at least a constant times $D$. The known row balance is internal to the histories. No continuation is required. \hfill$\square$

\subsection{More positions, including equal weights}

The endpoint laws extend to any fixed number $s\ge2$ of distinct
positions with fixed positive coefficients $w_1,\ldots,w_s$.
A token has score $\sum_{a=1}^s w_a u_{i_a}$ and one sign.
For $d\ge4s+4$, $n\ge2$ and $0<\eps\le c_{s,w}$ both formulas
in Theorem~\ref{th:entropy} hold with $D=d^s$ and constants
depending only on $s,w$. This includes symmetric pairs.
Although equal weights can identify permutations of a key, the
lower constructions use disjoint coordinate sets for each role.

\smallhead{Bounded upper bound.}
Expand $\prod_a(1+A^{(a)}_{i_a})$ with
$A^{(a)}_j=e^{w_a u_j}-1$. Each subset of roles uses exactly
its sign-specific marginal, including the full tensor.
There are $b=2^s$ margins per cell, counting the empty and full sets.
Round $hX/n$ within each entry's floor and ceiling, preserving total
mass exactly and every marginal entry to within $2b$.
To see this keep the sum and all marginal entries incident to
more than $2b$ live fractional cells fixed. With $m$ live cells
there are fewer than $m/2$ such entries by incidence counting.
The sum is integral, so $m=1$ cannot occur. With $m\ge2$ there
is a nonzero null direction, including at $m=2$. Move until a
fractional cell reaches a boundary and repeat. Once a constraint
is dropped or ignored, the remaining incident entries can change
it by at most $2b$ in total. The normalized mass error per class
is at most $2b\prod_a(1+\nm{A^{(a)}}_1)/h\le 2be^{\sum_a w_a}/h$.
The denominator divided by $n$ is at least $e^{-\max_a w_a}$.
Rounding with $h=\min(n,\lceil C_{s,w}/\eps\rceil)$ suffices.

\smallhead{Bounded lower bound.}
Use $m=\lfloor(d-s)/s\rfloor$ disjoint choices per role.
Put $\lfloor n/2\rfloor$ positives on this grid and use a
fixed disjoint negative anchor for the rest. Measure every
subset of a candidate tuple by setting the indicated coordinates
to $1/s$. As in Section~3 the negative reference converts any
shared state to a difference of at most $C_{s,w} n\eps$ in each
positive mass. The alternating sum over subsets isolates the
cell count times $\prod_a(e^{w_a/s}-1)>0$. The same integer
spacing and composition argument with $m^s$ cells proves the
lower bound for sufficiently small $\eps$.

\smallhead{Unrestricted queries.}
The relative code applies verbatim with at most $2d^s$ cells.
For a matching lower bound regard the first $s-1$ roles as
$m^{s-1}$ rows and the last role as $m$ columns.
Reserve one extra last coordinate for balancing each row,
and pad on a tuple outside all data roles.
Use the same $L$ positives and $L$ negatives per used row.
To read a selected row assign each of its first $s-1$ coordinates
logit contribution $T=\log(100 n(n+1)/\eps)$ by dividing by its
own $w_a$. Give the selected last coordinate contribution
$\ln(1+2L/a)$ for $a\ge1$. Every outside row loses at least
$T$ on the prefix. Its last multiplier is at most $n+1$.
The same internal response $x/(x+a)$ is therefore accurate
within $2n(n+1)e^{-T}\le\eps/50$. No asymmetry is required.

For $n<d^s$ use $r=\min(m^{s-1},\lfloor n/2\rfloor)$ rows
and $L=\min(\lfloor m/2\rfloor,\lfloor n/(2r)\rfloor)$ distinct
positive columns in each. If $r<m^{s-1}$ then $L=1$ and
$r\log m=\Omega_s(n\log d)$. Otherwise $rL=\Theta_s(n)$ and
$m/L\ge\max(2,c_s d^s/n)$, giving the same entropy order.
For $n\ge d^s$ take $R=\lfloor n/(2m^s)\rfloor$, $L=mR$,
and the same independent geometric levels per cell as above.
This proves the dense case and completes both extensions.
\section{Information left after every margin is known}

Exact marginals can be cheap in applications. Could disclosing them remove the main lower bound? The following families hide both the locations and orientations of joint effects. They use the classical $2\times2$ checkerboard switch for tables with fixed margins.

\begin{proposition}\label{prop:switch}
Let $t,m$ be positive integers with $4tm\le d$, and $k=t^2m$. There are histories of length $4k$ with identical class-specific row and column sums requiring at least
\[
 k+t^2\log_2(m!)
\]
additional bits at any $\eps<\gamma/(8ke^2)$, even on the nonnegative unit $\ell_1$ ball. Further, for $w=\lfloor d/4\rfloor$ and every integer $r\ge1$, there are histories of length $4rw^2$ with identical margins requiring at least $w^2\log_2(r+1)$ bits at $\eps<\gamma/(4rw^2 e^2)$.
\end{proposition}

\begin{proof}
Form $tm$ disjoint pairs of row coordinates and $tm$ disjoint pairs of column coordinates, using $4tm$ coordinates in total. Divide the pairs on each side into $t$ groups of $m$. Between each row group and column group choose an arbitrary perfect matching of pairs. The resulting $k$ matched blocks are active. In each active block place one token per cell with signs
\[
 \eta\begin{pmatrix}1&-1\\-1&1\end{pmatrix},
 \qquad \eta\in\{-1,1\}
\]
chosen independently. Each coordinate has $t$ tokens of each sign in its assigned role.

Probe the first coordinate of a row pair and the first of a column pair with weights $1/2$ each. Every block outside the selected intersection contributes zero to the numerator, by cancellation in one direction. An active intersection contributes $\eta\gamma$. An inactive one contributes zero. The denominator lies in $(0,4ke^2]$. A status or orientation difference therefore separates responses by at least $\gamma/(4ke^2)$. There are $(m!)^{t^2}2^k$ distinct choices.

For the second claim activate all $w^2$ blocks on $w$ pairs per side, using $r$ copies of each block. Choose independently how many copies have positive orientation. Every cell has total count $r$, so the denominator is identical across choices. A change of one in an orientation count changes the numerator of that probe by $2\gamma$. The denominator is at most $4rw^2 e^2$. The $(r+1)^{w^2}$ choices give the stated bound.
\end{proof}

When $d=4tm$, $D/k=16m$. Thus the first bound is $\Theta(H(D,k))$ even for $m=1$ and matches the full bounded rate at $\eps$ a sufficiently small constant times $1/k$. The second matches the dense precision regime when $\eps$ is a sufficiently small constant times $1/(rw^2)$. This establishes tightness along these families. It does not give a conditional bit law for every possible marginal table. Margins supported on a single row, for instance, already determine the joint table.

\section{A certificate using exact margins}

Return to $\nm u_1\le1$. We now give a computable upper bound for individual histories with exact margins. The previous rate-optimal construction has a large worst-case constant and may discard the margins. The following construction trades some storage for a smaller empirical certificate.

\smallhead{Residual bounds.}
For each sign retain the margins, a nonnegative lower table $Y^\sigma$ and a common cap $\delta$ such that $0\le X^\sigma-Y^\sigma\le\delta$ entrywise. Omit the superscript locally. Let $r,c,w$ be the row sums, column sums and total of this residual, available by subtraction. Then for $i\ne j$,
\[
 L_{ij}=\max(0,r_i+c_j-w)\le X_{ij}-Y_{ij}
 \le U_{ij}=\min(\delta,r_i,c_j).
\]
Take $L_{ii}=U_{ii}=0$. The lower bound uses the fact that the union of the row and column has mass at most $w$. Form the interval for $Z_\sigma$ from \eqref{eq:parts} using $Y$ in the last term and adding the intervals $A_i B_j [L_{ij},U_{ij}]$, swapping endpoints for negative coefficients. Raise its lower endpoint to at least
\[
 N_\sigma\exp\bigl(u^\T(3R^\sigma+C^\sigma)/N_\sigma\bigr)
\]
by Jensen's inequality. An absent class gives a constant response and can be handled separately. The ratio is increasing in $Z_+$ and decreasing in $Z_-$. Use opposite corners to obtain $[f_-,f_+]$.

\smallhead{Two reads.}
The midpoint has error at most half the interval width. A second estimate completes the residual by $rc^\T/w$ when $w>0$ and zero otherwise. This independence approximation can violate the diagonal or cap. Clip each resulting channel mass to its interval before forming the ratio. For either estimate $g$, the maximum of $g-f_-$ and $f_+-g$ certifies its error. In particular, the midpoint guarantee does not automatically transfer to the independence read.

\begin{proposition}\label{prop:cert}
Set $b_*=\max_{\sigma,i,j}(U^\sigma_{ij}-L^\sigma_{ij})$ and $\lambda=\nm{\sum_\sigma(3R^\sigma+C^\sigma)}_\infty/n$. The midpoint error is uniformly bounded on the signed unit $\ell_1$ ball by
\[
 5.2\,b_* e^\lambda/n.
\]
\end{proposition}
\begin{proof}
First, $\sum_{i\ne j}|A_i B_j|\le5.2$ as verified in Section~\ref{sec:envelope}. Thus each channel interval has width at most $5.2 b_*$. Summing the Jensen lower bounds and applying Jensen again gives total mass at either corner at least $n e^{-\lambda}$ by duality. Apply \eqref{eq:ratio} between the two corners and divide the resulting width bound by two.
\end{proof}

\smallhead{A sharper family certificate.}
On nonnegative queries both corner totals are at least $n$. For $u=(3e_i+e_j)/4$, $i\ne j$, the off-diagonal coefficient sum is exactly
\[
 \kappa=(e^{9/4}-1)(e^{1/4}-1)+(e^{3/4}-1)^2 < 3.659.
\]
The same proof gives midpoint error at most $\kappa b_*/n$ simultaneously on this entire family. The rational exponential majorant below verifies the numerical inequality.

The interval construction requires no assumption that the different cell endpoints can occur together. Taking all endpoints independently is a source of conservatism.

\subsection{Verifying the coefficient constant}\label{sec:envelope}

Let $s_i=|u_i|$. For nonnegative $a,b$ we have $(e^a-1)+(e^b-1)\le e^{a+b}-1$. Since $\sum_i s_i\le1$, it follows that
\[
 \sum_{i\ne j}|A_i B_j|
 \le\sum_i(e^{3s_i}-1)(e^{1-s_i}-1)
 \le \sup_{0<x\le1}\frac{e^{3x}-1}{x}(e^{1-x}-1).
\]
Here is a reproducible finite rational check of the last upper bound. For $0\le x\le3$ define
\[
 E(x)=\sum_{\ell=0}^{16}\frac{x^\ell}{\ell!}
      +\frac{x^{17}}{17!}\frac{1}{1-x/18}.
\]
This bounds $e^x$ from above by comparison of consecutive tail terms. The first factor in the supremum increases by its power series and the second decreases. With $l=j/512$, $h=(j+1)/512$, the check is
\[
 \max_{0\le j<512}\ \frac{E(3h)-1}{h}\,(E(1-l)-1)
 <\frac{26}{5}.
\]
The supplied \textit{envelope.py} evaluates the left side by integer fractions, giving approximately $5.169978$. The exclusion of the diagonal is important for this constant.

\subsection{Obtaining the lower table}

\smallhead{Static floor.}
For integer capacity $K\ge1$, set $h=\lfloor n/K\rfloor+1$, retain $\lfloor X^\sigma/h\rfloor$ and use $Y^\sigma=h\lfloor X^\sigma/h\rfloor$ with $\delta=h-1$. Across both signs the sum of stored counts is at most $K$. This construction assumes full access to the counts at encoding time. Two controls retain $Y=0$, using either $\delta=n$ or the exact peak cell count as side information.

\smallhead{Mergeable counters.}
Pool the cells of both signs, retaining at most $K$ counters. Given a nonnegative combined table, subtract its $(K+1)$st largest entry $z$ from all entries, truncating at zero. Use $z=0$ when there are at most $K$ positive entries. To merge two summaries add the lower tables and prune again. Add the two incoming deficits and the new decrement $z$ to obtain $\delta$. For any binary merge tree, induction gives
\[
 0\le X^\sigma-Y^\sigma\le\delta,\qquad
 (K+1)\delta+\sum_{\sigma,i,j}Y^\sigma_{ij}\le n.
\]
Indeed, each entry loses at most $z$ and the total loss is at least $(K+1)z$. This is the usual frequent-items argument \cite{merge,med,kutz}. Margins are merged by addition. Both constructions therefore certify a midpoint error at most $5.2e^\lambda/K$, with the sharper observed width available in Proposition~\ref{prop:cert}.

Exact margin storage can grow with $n$. Neither of these two practical constructions is claimed to attain the static entropy rate. The static floor and peak controls have no asserted merge operation.

\subsection{What a margin approximation leaves out}

For a present class let $E^\sigma=X^\sigma-
R^\sigma(C^\sigma)^\T/N_\sigma$, including the diagonal.
Write $\Delta=\sum_\sigma\sum_{ij}|E^\sigma_{ij}|/n$,
taking absent classes as zero. Then $\Delta/2$ is the
class-weighted total variation from independence.
The error in the unnormalized class mass is exactly
$A^\T E^\sigma B$. On the unit ball its absolute value is at
most $C_0\max_{ij}|E^\sigma_{ij}|$ for
$C_0=(e^3-1)(e-1)$. This includes the artificial diagonal in
the product distribution. Equation~\eqref{eq:ratio} thus
certifies the plain product estimate with uniform error at most
$2e^3 C_0\max_{\sigma,i,j}|E^\sigma_{ij}|/n$.

A static refinement with exact margins rounds every residual
toward zero to a multiple of $\eta n$, with
$\eta=\eps/(2e^3 C_0)$. The signed units have total absolute
count at most $\Delta/\eta$. Positive and negative channels
of the corrected mass can be individually clipped at zero,
which decreases each mass error. Their sum is positive since the
original sum is at least $ne^{-3}$ and $\eps<1$.
The uniform error is then at most $\eps$. Given the margins
and a public bound $\Delta\le\Delta_0$, a composition with slack
among $4D+1$ cells takes $O(H(D,\lfloor\Delta_0/\eta\rfloor))$
extra bits, or zero if the integer budget vanishes.
Large total variation alone need not force a large error.
The residual can be dispersed over many cells or have little
contraction along the queries actually used.

\subsection{Why length information can cost bits}

Consider deterministic arbitrary merges on histories up to a
public horizon $N$, with no free clock and no external length
at an update or read. Even at $u=0$ and $\eps\le1/20$ the
worst state needs $\Omega(\log N)$ bits. If two unary positive
prefixes of lengths $1\le i<j\le\lfloor N/8\rfloor$ along a
left fold have identical states, repeatedly append $j-i$ positives.
At some first length $l\ge3i$ the state still agrees with length
$i$ and $l<3i+j\le N/2$. Append $i$ negatives to both.
The answers are zero and at least $1/2$, a contradiction.
All tokens may share one key. Conversely exact counts use
$O_d(\log N)$ bits. Thus for fixed $d,\eps$ there is a strict
separation from the bounded static code. This argument leaves
open the clock-assisted model and variable-dimension tradeoffs.
\section{A small reproducible response test}

\smallhead{Data and target.}
Use the 1,797 handwritten digit images bundled with scikit-learn \cite{digits}. With NumPy's \textit{default\_rng(1601)}, permute the images, center all 64 pixels by the means of the first 1,400 images, then draw a $64\times128$ matrix of independent standard normals. Take the top two projected coordinates in descending order with stable ties. For an image with pair $(i,j)$ use $(3e_i+e_j)/4$ as its feature. Gallery values are $+1$ for digits at least five and $-1$ otherwise. The remaining 397 features are the primary queries $u$. The target is the exact attention response. No classifier is trained or evaluated.

A second gallery uses 65,536 draws with replacement from the first gallery followed by independent Gaussian pixel noise of standard deviation three, before projection. The RNG continues from the matrix draw. The large gallery has many dependent rows. The primary queries remain clean. Additional tests use the 397 negated queries, all 256 signed axes, 256 random signed directions on 12 coordinates and 256 dense signed directions. For the last two use independent standard normal entries on their supports, normalized in $\ell_1$, with RNG seed 1602.

\smallhead{Protocol.}
Use $K=16,32,64,96,128,256,512$ for both floor and mergeable tables. In the latter case prune exact counts in consecutive chunks of 128 and merge adjacent summaries in a balanced tree, carrying an odd remainder forward. Test uniform samples of raw rows without replacement, using as many rows as fit the corresponding budget, with 16 draws per setting from RNG seed 1603. Also compare a separate degree-12 Taylor implementation using common keys and queries. The flow rounding, exact peak, one-term Taylor and direct marginal-only formula are additional controls introduced after inspecting the first results. In particular the exact peak was motivated by a floor code that stored no pair counts.

\smallhead{Bit accounting.}
Here $d=128$, $M=32512$, $B=\lceil\log_2(n+1)\rceil$, $p(v,m)=\lceil\log_2\binom{v+m-1}{v}\rceil$. Method, capacity and header width are public. To match the reference implementations, we include length in the measured payloads even though Theorem~\ref{th:entropy} treats it as public. Two class totals determine $n$. The exact margins cost
\[
 P=2B+2\sum_\sigma p(N_\sigma,d).
\]
With $J=\lceil\log_2(K+1)\rceil$, mergeable storage reserves $P+B+J+K(15+B)$ bits, including the decrement, active length and addresses. Static flooring reserves $P+p(K,M+1)$, or uses $P+J+p(s,M)$ when the quotient table sums to $s$. The peak adds $B$ bits to $P$. Controlled rounding uses the largest $h\le n$ with $B+p(h,M)$ within the floor budget. We treat that $h$ as public given the allowed budget and $n$.

The counts describe attainable payload lengths. Temporary memory for construction, enumerative coding and query arithmetic is excluded. A dense implementation of the interval read takes $O(d^2)$ time, and the supplied implementation uses dense workspace. These comparisons do not measure runtime or model memory on a device.

\subsection{Accuracy and certificate costs}

\begin{center}
\small
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
$n$ & State & Bits & Used & MAE & Worst & Local & Ball\\
\midrule
1,400 & Margins & 2,052 & 2,052 & .00396 & .01712 & .02960 & .15147\\
 & Peak & 2,063 & 2,063 & .00375 & .01443 & .02843 & .08223\\
 & Merge 32 & 2,901 & 2,641 & .00325 & .01241 & .02185 & .05193\\
 & Merge 64 & 3,734 & 3,734 & .00301 & .01140 & .02021 & .04761\\
 & Floor 128 & 3,255 & 2,089 & .00296 & .01129 & .01986 & .04328\\
 & Floor 512 & 5,857 & 3,225 & .00117 & .00449 & .00496 & .00866\\
\midrule
65,536 & Margins & 4,822 & 4,822 & .00330 & .01318 & .02622 & .08564\\
 & Peak & 4,839 & 4,839 & .00155 & .00667 & .01175 & .02114\\
 & Merge 32 & 5,869 & 5,677 & .00293 & .00947 & .02238 & .04821\\
 & Merge 128 & 8,943 & 6,863 & .00175 & .00581 & .01328 & .02393\\
 & Floor 128 & 6,025 & 4,830 & .00289 & .00934 & .02206 & .04606\\
 & Floor 512 & 8,627 & 4,901 & .00101 & .00423 & .00675 & .01151\\
\bottomrule
\end{tabular}
\end{center}
{\small\color{graytext}Table 1. Midpoint estimates. MAE, worst absolute error and largest local certificate radius use the 397 primary queries. Ball is the analytic bound on all signed unit $\ell_1$ queries. Bits reserves capacity for the interaction state. Used charges occupied slots or the variable-length quotient code. Values shown to five decimals.\par}

\smallhead{What the small states keep.}
Margins alone certified every primary response at $0.05$, yet their analytic whole-ball bounds exceed $0.05$ in both galleries. Mergeable capacities 64 and 32 respectively brought those bounds below $0.05$. Their largest residual widths $b_*$ were 11 and 536. The corresponding $\lambda$ values were $0.15286$ and $0.12547$. Among the additional probes, the largest observed mergeable midpoint errors for these capacities were $0.00399$ and $0.00165$ or smaller, and signed axes were exact up to roundoff.

Floor 128 kept only two quotient units in the small gallery and none in the large one. In the latter case it conveyed a cap of 512 through a zero quotient table. The true peak was only 235, so a single peak count substantially improved the certificate. The peak of 19 in the small gallery was insufficient for this bound to reach $0.05$. For the restricted family $u=(3e_i+e_j)/4$, however, the sharper bound $\kappa b_*/n$ puts both peak summaries below $0.05$. Their respective bounds are below $0.0497$ and $0.0132$ on \emph{every} ordered pair, including unseen pairs. This last comparison was made after observing the peak counts.

\smallhead{Exact controls.}
Raw histories cost $B+15n$ bits, or 21,011 and 983,057 bits. A full composition costs $B+p(n,M)$, or 8,420 and 89,873 bits. For $\ell$ occupied signed cells use
\[
 B+\lceil\log_2(M+1)\rceil+\Big\lceil\log_2\binom M\ell\Big\rceil+
 \Big\lceil\log_2\binom{n-1}{\ell-1}\Big\rceil
\]
bits for length, occupancy, support and a positive composition. The observed $\ell$ values of 930 and 14,454 yield 7,394 and 82,122 bits. Alternatively encode the $2d$ signed row totals $r_a$ and a composition among $d-1$ columns for each row. Including length, the cost is $B+p(n,2d)+\sum_{a=1}^{2d}p(r_a,d-1)$, or 7,416 and 78,941 bits. Both adaptive lengths describe the observed galleries. The full composition bound applies to all galleries at each length. These much smaller exact controls are the relevant comparison for a static table.

\subsection{Do simpler estimates explain the gain?}

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & \multicolumn{2}{c}{1,400 tokens} & \multicolumn{2}{c}{65,536 tokens}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Read & Bits & MAE & Bits & MAE\\
\midrule
Gallery mean & $2B$ & .08682 & $2B$ & .04937\\
Linearized exponential & 2,052 & .05702 & 4,822 & .03215\\
Drop joint term & 2,052 & .00208 & 4,822 & .00095\\
Independence, margins & 2,052 & .00212 & 4,822 & .00088\\
Independence, merge 64 / 32 & 3,734 & .00183 & 5,869 & .00087\\
Uniform sample, merge budget & 3,734 & .05559 & 5,869 & .05606\\
Controlled rounding, floor 128 budget & 3,251 & .00830 & 6,021 & .00310\\
Degree 12, capacity 4 / 12 per order & 2,427 & .08656 & 7,523 & .04920\\
\bottomrule
\end{tabular}
\end{center}
{\small\color{graytext}Table 2. Primary queries. Bits are charged for the state used by each read, with capacities before occupancy discounts. Slashes denote the two gallery settings. Uniform sampling averages 16 draws. Other rows use fixed states.\par}

The linearized estimate uses $N_\sigma+(3R^\sigma+C^\sigma)^\T u$. Dropping only the last term of \eqref{eq:parts} keeps the exact nonlinear one-coordinate effects. The latter control achieves smaller MAE than the certified midpoint on both galleries, and slightly beats independence on the clean one. For $u_i=u_j=-1/2$, a token at $(i,j)$ has truncated weight $e^{-3/2}+e^{-1/2}-1<0$. Clipped independence using margins alone attains worst primary errors $0.01289$ and $0.00624$, with largest local certificates $0.03758$ and $0.03263$ or smaller. Extra pair information bought a stronger certificate here, with a small effect on average error.

Uniform samples used 248 and 390 rows with between-draw standard deviations of MAE $0.02371$ and $0.01991$. Controlled rounding used 420 and 907 units, respectively. The refined bound $129/h$ still exceeds $0.05$ at both sizes. The degree-12 control prunes sorted monomial sums for numerator and denominator by magnitude after each chunk and merge, retaining the constant term exactly. It uses its own nearby budgets, and its $0.05$ certificate fails on every primary query at the settings shown. This is one implementation of a more general feature approximation.

\smallhead{Audit.}
Each of the 30 main states saw 1,562 queries. The exact histogram read agreed with a direct token read on the primary queries. All 46,860 intervals contained the exact response within $10^{-11}$. The arithmetic bound is analytic. Floating-point evaluation itself is not interval-certified. The replication also checked exact composition-code round trips for all four margins and both floor-128 encodings, 48 distinct fixed-margin switch patterns, 27 sparse supports and 15 comparisons of count levels. These finite checks supplement the proofs.

\smallhead{Replication.}
The directory \textit{deep/xfactor} contains \textit{test.py} for the main protocol, \textit{extra.py} for the static controls, \textit{taylor.py} for the polynomial comparison, \textit{envelope.py} for the rational bound and \textit{check.py} for finite packings and coding. Results used Python 3.12.16, NumPy 2.3.5, SciPy 1.17.0 and scikit-learn 1.8.0 with one BLAS thread. The primary protocol used one fixed feature projection. No error bar over representations or source populations is implied.

\subsection{A pretrained head diagnostic}

We extracted all twelve first-layer heads of the frozen
\href{https://huggingface.co/sentence-transformers/all-MiniLM-L6-v2}{all-MiniLM-L6-v2}
encoder. We concatenated title and description on each record of the
\href{https://raw.githubusercontent.com/mhjabreel/CharCnn_Keras/master/data/ag_news_csv/test.csv}{AG News test file},
keeping at most 128 tokens including special tokens and using no
padding. The first 64 records calibrate the following map per head.
Threshold the first value coordinate at its pooled median.
For each original key $k$ take the two largest absolute coordinates
$i,j$ in descending order, each with its sign as a separate category.
Replace the key by $\lambda(3e_i+e_j)$ in this 64-category
dictionary. The least-squares scale is the calibration mean of
$(3|k_i|+|k_j|)/10$. For an original query $q$ set
$u=\lambda(q,-q)/\sqrt{32}$. Each article supplies its own
history of keys. Each token queries the entire article, including itself and later tokens. These are bidirectional encoder reads.

On the next 256 records, 14,439 tokens gave 173,268 reads. Projected query norms $\|u\|_1$ ranged from $1.7702$ to $77.6909$. Every query lay outside the unit ball of \eqref{eq:bounded}.
For each read we computed the true softmax average of the
thresholded signs with the original keys, and again with the
categorical keys. Table~\ref{t:heads} separates this change
from errors relative to the categorical target. The drop rule
omits $A^\T X^\sigma B$. No negative class mass occurred.
The other rules complete the residual by independence without
interval clipping. For capacities 8 and 32 the lower table uses
balanced adjacent merges with the last odd block carried forward.

\setcounter{table}{2}\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
Quartile & $\nm u_1$ & Peak & Key change & Drop & Margins & 8 & 32\\
\midrule
1 &3.91&.074&.0926&.0022&.0020&.0019&.0016\\
2 &5.58&.107&.1382&.0042&.0038&.0036&.0031\\
3 &7.09&.140&.1766&.0069&.0062&.0058&.0051\\
4 &26.71&.558&.4577&.0857&.0763&.0745&.0712\\
\bottomrule
\end{tabular}
\caption{Means over equal quartiles of the projected query norm.
Peak is the largest original attention probability.
Key change and the last four columns report mean absolute errors
on the same sign values. The head parameters remain frozen.}
\label{t:heads}
\end{table}

\begin{center}
\begin{tikzpicture}[x=1.08cm,y=.71cm,font=\footnotesize]
\foreach \y/\s in {0/.001,0.95424/.003,2/.01,2.95424/.03,4/.1}{
 \draw[graytext!35] (.8,\y)--(4.2,\y);
 \node[left] at (.8,\y){\s};}
\foreach \j in {1,2,3,4}{\node[below] at (\j,-.05){Q\j};}
\draw[clay,thick] plot[mark=square*,mark size=1.8pt] coordinates {(1,.675)(2,1.240)(3,1.672)(4,3.866)};
\draw[pine,thick] plot[mark=*,mark size=2pt] coordinates {(1,.416)(2,.996)(3,1.407)(4,3.705)};
\node[anchor=west,clay] at (4.45,3.86){Drop};
\node[anchor=west,pine] at (4.45,3.28){32 counters};
\node[anchor=west] at (4.45,1.68){Mean absolute error};
\node[anchor=west] at (4.45,1.14){Logarithmic scale};
\end{tikzpicture}
\end{center}

Head 2 (zero-based) has mean original peak $.9991$ and
categorical errors $.2104$ for Drop and $.1762$ at 32 counters.
For head 7 the corresponding numbers are $.0889$, $.0024$ and
$.0018$. The original-to-categorical changes are $.6889$ and
$.0894$. Thus the choice of dictionary costs much more than
the average gain from storing pairs. The observed dependence
$\Delta/2$ averages $.875$ despite the small errors in the
lowest quartile.

\smallhead{How much does one head contribute?}
In the highest quartile, 14,439 of 43,317 reads come from head 2. It accounts for $81.88\%$ of the summed Drop error and $79.00\%$ of the summed reduction from Drop to 32 counters. Excluding it while keeping the quartile membership fixed reduces the mean gain from $.01444$ to $.00455$. Against independent margins, 32 counters reduce the top-quartile mean error by $.00508$, but yield a strictly smaller error on only $48.16\%$ of reads. A further 8,150 reads tied exactly in this computation. The supplement supplies the per-read array and \textit{head\_scope.py} to check these comparisons.

The split is descriptive. Token reads within
a document are dependent, heads differ across quartiles,
and a concentrated attention pattern alone does not identify
an induction mechanism. These comparisons measure a scalar
diagnostic with fixed signs, without a claim about the original
vector output or downstream quality.
\section{Prior work and limits}

\smallhead{What the bit laws add.}
Compression barriers and discrepancy methods study streaming attention \cite{barrier,balance}. Uniform attention coresets \cite{lak} measure the size of a retained sample. A count code for a fixed dictionary can use many fewer bits than a list of tokens. He and Yu \cite{hy1,hy2} distinguish current outputs from information exposed by common suffixes. Their work already uses relative precision and doubly logarithmic exponent storage for weights \cite[Corollary 24]{hy1}. Their finite-horizon result \cite{hy2} studies an orthogonal dictionary and includes all-prefix guarantees. In this paper the reference mass is part of the initial history. The issue is how many joint cells the current scalar read can resolve when two query coordinates can vary in strength. The joint rates in Theorem~\ref{th:entropy} concern precisely this restricted observation model.

\smallhead{Tools.}
The related norm-ball analysis \cite{key} allows continuous keys and sparse exclusions. Its digits comparison uses the same projection and galleries, so the polynomial benchmark here is a replay. The entropy form of the sparse regime is familiar from finite-dimensional sequence embeddings \cite{entropy}. Exact marginal constraints in contingency-table estimation \cite{sketch}, simultaneous rounding \cite{round}, mergeable counters \cite{merge,med} and pointwise matrix summaries \cite{kutz} are established. The decomposition \eqref{eq:parts} is an elementary expansion of a product. We use these tools to bound the error of a normalized ratio. No general advantage over polynomial attention or learned feature maps follows from one projection of digits.

\smallhead{Unresolved.}
The theorem separates two scales of query strength. It leaves open the sharp interpolation as the radius varies between them, and the cost of a state that must remain optimal through online updates and arbitrary merges. The empirical result is limited to approximation of a fixed categorical head. For learned keys the categorization loss can dominate. The radius law leaves the dense intermediate range open. The clock-free separation does not characterize streaming with a public position counter.


\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1.8pt}\setlength{\parskip}{0pt}
\bibitem{key} K. Tyagi. \emph{How much of a key must attention remember?} Companion manuscript, 2027.
\bibitem{merge} P. K. Agarwal et al. \href{https://cse.hkust.edu.hk/~yike/pods12-mergeable.pdf}{Mergeable Summaries}. PODS, 2012.
\bibitem{med} D. Anderson et al. A High-Performance Algorithm for Identifying Frequent Items in Data Streams. \arx{1705.07001}.
\bibitem{barrier} T. Haris and K. Onak. Compression Barriers for Autoregressive Transformers. \arx{2502.15955}.
\bibitem{hy1} J. He and D. Yu. Append-Observational Geometry and Nonlinear Widths of Softmax Attention States. \arx{2611.38381}.
\bibitem{hy2} J. He and D. Yu. Finite-Horizon Observability and Streaming Complexity of Softmax Attention. \arx{2612.10650}.
\bibitem{round} D. E. Knuth. \href{https://doi.org/10.1137/S0895480194264757}{Two-Way Rounding}. SIAM Journal on Discrete Mathematics, 1995.
\bibitem{balance} E. Kochetkova et al. Streaming Attention Approximation via Discrepancy Theory. \arx{2502.07861}.
\bibitem{entropy} M. Kossaczk\'a and J. Vyb\'iral. Entropy numbers of finite-dimensional embeddings. \arx{1802.00572}.
\bibitem{kutz} K. Kutzkov. Deterministic algorithms for skewed matrix products. \arx{1209.4508}.
\bibitem{sketch} P. Li, K. W. Church and T. J. Hastie. \href{https://web.stanford.edu/~hastie/Papers/Ping/sketch_tr.pdf}{A Sketch-based Sampling Algorithm on Sparse Data}. 2006.
\bibitem{lak} E. Liberty, A. Andoni and E. Kleiner. Nearly Optimal Attention Coresets. \arx{2605.05602}.
\bibitem{digits} Scikit-learn. \href{https://scikit-learn.org/stable/modules/generated/sklearn.datasets.load_digits.html}{Digits data set}. Bundled copy in release 1.8.0.
\end{thebibliography}
\endgroup
\end{document}